\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Binary ranks and triple colorings determined by meets},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newcommand{\N}{\mathbb N}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\cR}{R}

\begin{document}
\title{Binary ranks and triple colorings\\ determined by meets}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 29, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematics, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex found the product bound for ranks and the bound in terms of the number of leaves.
Anthropic's Claude rechecked the proofs, added the sharpness results, the comparison with Ramsey numbers and the exact finite values, searched the literature, wrote the paper and prepared the partial Lean verification.
Codex then sharpened the leaf bound, proved the small cases without a solver, analyzed the finite recursion asymptotically and revised the text and verification.
The paper has not been independently refereed.}

\begin{abstract}
    Three leaves of a rooted binary tree determine two distinct pairwise meets.
    We study two-colorings of triples for which the color depends only on these two nodes.
    If the largest homogeneous sets of the two colors have $a+1$ and $b+1$ leaves, respectively, then the tree has at most $2^{ab}$ leaves, whatever its shape.
    Using the exponential improvement for diagonal graph Ramsey numbers, we reduce the exponent to $(1-\delta)ab+\delta$ for an absolute $\delta>0$.
    The proof bounds the product of the two branch sizes and sums differences of squares along a path.
    For sets of nodes with no infinite chain we bound a transfinite version of the Horton--Strahler number by the Hessenberg product of two homogeneous ranks.
    We attain this bound at $(\omega,\omega)$ and determine the exact maximum at $(n,\omega)$ for every finite $n$.
    For finite ranks we relate the maximum to graph Ramsey numbers and determine the growth of a recursive upper bound when one parameter is fixed.
\end{abstract}

\maketitle

\section{Introduction}

Many colorings of triples in Ramsey theory are read off a binary tree.
Three leaves $x,y,z$ of a binary tree determine two nodes, the meet $v$ of all three, and the meet $w$ of those two which lie on the same side of $v$.
In the classical stepping-up lemma of Erdős and Hajnal the input has uniformity at least three \cite[Theorem~1]{CFS2013}.
The construction uses splitting levels and the order in which the splits occur.
For recent versions and a comparison of the hypotheses see \cite[Sections~1--2]{Lysenstoen2026}.
Here the input is a coloring of comparable pairs of nodes.
We allow the color $c(v,w)$ of a triple to depend on the full positions of the nodes $v,w$, and the tree may have any shape.

Write $R_3(t,t)$ for the least size forcing a homogeneous $t$-set in every two-coloring of triples.
The classical bounds are $2^{ct^2}<R_3(t,t)<2^{2^{Ct}}$ for some positive constants $c,C$ \cite[Section~16]{EHR1965}, \cite[p.~2]{CFS2010}.
We give an upper bound on the number of leaves for the more restricted colorings described above.
Our estimate also distinguishes the two colors.

\begin{theorem}\label{thm:leaves}
    Let $T$ be a finite rooted tree with $N\ge2$ leaves and two children at every inner node.
    Color the triples of leaves with two colors so that the color depends only on the two meets.
    Let $a+1$ and $b+1$ be the largest sizes of sets of leaves homogeneous in colors $0$ and $1$, respectively.
    Then
    \begin{equation}\label{eq:leafmain}
        \log_2 N\le (1-\delta)ab+\delta\le ab
    \end{equation}
    for an absolute constant $0<\delta<1$.
    In particular, some homogeneous set has at least $1+\sqrt{\log_2 N}$ leaves.
\end{theorem}

We first prove $\log_2 N\le ab$ using only the classical binomial bound for graph Ramsey numbers.
The strict saving for $ab>1$ uses the theorem of Campos, Griffiths, Morris and Sahasrabudhe \cite{CGMS2023}.
If neither color has a homogeneous set of $t\ge3$ leaves, then $N\le 2^{(1-\delta)(t-2)^2+\delta}$.
This restriction concerns only colorings determined by meets.

The two parameters in Theorem~\ref{thm:leaves} have a useful interpretation as ranks of sets of nodes.
Let $\lambda$ be an ordinal, and let $2^{<\lambda}$ be the tree of all binary sequences of length less than $\lambda$, ordered by extension.
For $A\subseteq2^{<\lambda}$, $v\in2^{<\lambda}$ and $i\in\{0,1\}$ let $A_i(v)$ be the set of all $w\in A$ which extend the sequence $v$ followed by $i$.
We assume that $A$ contains no infinite strictly increasing sequence.
Let $c$ be a map to $\{0,1\}$ defined on all pairs $(v,w)$ of nodes of $A$ such that $w$ properly extends $v$.
For $v\in A$ and $s\in\{0,1\}$ put
$$
    A_i^s(v)=\{w\in A_i(v):c(v,w)=s\}.
$$
The three ranks are defined by recursion.
\begin{equation}\label{eq:ranks}
    \begin{aligned}
        r(A)&=\sup_{v\in A}\bigl(\min_{i}r(A_i(v))+1\bigr),\\
        N_s(A)&=\sup_{v\in A}\bigl(\bigl(N_s(A_0^s(v))\oplus N_s(A_1^s(v))\bigr)+1\bigr).
    \end{aligned}
\end{equation}
Here $\oplus$ and $\otimes$ are the natural sum and product of Hessenberg \cite{Carruth1942}.
In Cantor normal form one adds like coefficients and multiplies as for polynomials, using $\omega^\alpha\otimes\omega^\beta=\omega^{\alpha\oplus\beta}$.
The supremum of the empty set is zero.
The recursion makes sense, since otherwise repeated passage to the sets $A_i(v)$ would give an infinite increasing sequence in $A$.

For finite $A$ these numbers have a simple meaning.
We count levels beginning with level zero, so a tree consisting of a root alone has one level.
A \emph{pattern} in $A$ is a finite set $P\subseteq A$ which contains the longest common initial segment of any two of its nodes.
It is \emph{homogeneous} of color $s$ if $c(v,w)=s$ for all $v,w\in P$ such that $w$ properly extends $v$.
Then $r(A)$ is the largest number of levels of a complete binary tree which can be mapped into $A$ so that left and right descendants are preserved.
For the inner nodes of a finite binary tree we obtain its Horton--Strahler number in the convention that a leaf has order zero.
The number $N_s(A)$ is the largest size of a homogeneous pattern of color $s$.
Indeed, a nonempty pattern has a least node $v$, and the two parts strictly above $v$ in a homogeneous pattern of color $s$ are homogeneous patterns in $A_0^s(v)$ and $A_1^s(v)$.
Conversely, any two such patterns can be joined at $v$.
The same decomposition with equal depths on both sides gives the interpretation of $r(A)$.

\begin{theorem}\label{thm:product}
    For $A$ and $c$ as above,
    \begin{equation}\label{eq:product}
        r(A)\le N_0(A)\otimes N_1(A).
    \end{equation}
    There is an example with $N_0(A)=N_1(A)=\omega$ and $r(A)=\omega^2$, where equality holds.
    For $n\in\N$ the largest value of $r(A)$ over all $A$ and $c$ with $N_0(A)\le n$ and $N_1(A)\le\omega$ is $\omega\lfloor\log_2(n+1)\rfloor$.
\end{theorem}

So the natural product is the right bound for $(\omega,\omega)$, but not for $(n,\omega)$ with $n\ge2$.

We now turn to finite values.
We use $\N=\{0,1,\ldots\}$.
For $a,b\in\N$ let $\rho(a,b)$ be the largest $r$ such that the complete binary tree with $r$ levels has a coloring $c$ of its comparable pairs with $N_0\le a$ and $N_1\le b$.
We allow the empty tree with zero levels.
Then $\rho(a,b)\le ab$ by \eqref{eq:product}.
This is the same extremal problem as maximizing $r(A)$ over arbitrary finite sets of nodes with these two constraints.
Indeed, restricting to a complete binary pattern of $r(A)$ levels preserves meets and cannot increase either homogeneous rank.
Let $\cR(k,l)$ be the Ramsey number for graphs, the least $M$ such that every graph on $M$ vertices contains $k$ pairwise adjacent or $l$ pairwise nonadjacent vertices.

\begin{theorem}\label{thm:finite}
    For integers $a,b,a',b'\ge0$ and $i,j\ge1$ we have
    \begin{align}
        \rho(a+a',b+b')&\ge\rho(a,b)+\rho(a',b'),\label{eq:super}\\
        \rho(2^i-1,2^j-1)&\ge\cR(i+1,j+1)-1.\label{eq:ramsey}
    \end{align}
    Moreover, $\rho(1,b)=\lfloor\log_2(b+1)\rfloor$, $\rho(3,3)=5$, $\rho(4,4)=6$ and
    $$
        \rho(2,b)=
        \begin{cases}
           b & (0\le b\le 2),\\
           3 & (3\le b\le 4),\\
           4 & (5\le b\le 7),\\
           5 & (8\le b\le 10).
        \end{cases}
    $$
\end{theorem}

In particular, on complete binary trees there is a coloring through meets with no homogeneous set of five among $32$ leaves, but every such coloring on $64$ leaves has a homogeneous five.
The colorings behind \eqref{eq:ramsey} depend on levels only.
For triangle-free color classes of pairs, with any number of colors, the passage to triples is due to Jartoux, Keller, Smorodinsky and Yuditsky \cite[Observation~2.7]{JKSY2022}.

By \eqref{eq:super} and Fekete's lemma the limit of $\rho(a,a)/a$ exists in $(0,\infty]$ and is equal to the supremum.
From $\cR(6,6)\ge102$ \cite[Table~Ia]{Radziszowski} we get
\begin{equation}\label{eq:linear}
    \lim_{a\to\infty}\frac{\rho(a,a)}a\ge\frac{\rho(31,31)}{31}\ge\frac{101}{31}>3.25 .
\end{equation}
For all sufficiently large $a$ this gives $\rho(a,a)>3.25a$.

\begin{question}\label{q:growth}
    What is the order of growth of $\rho(a,a)$?
    Is it linear?
\end{question}

An upper bound $\rho(a,a)\le Ca^\theta$ with $\theta<2$ gives $\cR(k+1,k+1)\le1+C2^{\theta k}$ by \eqref{eq:ramsey}.
Such a bound with a base smaller than $4$ was an open problem since the paper of Erdős and Szekeres \cite{ErSz1935} until the work of Campos, Griffiths, Morris and Sahasrabudhe \cite{CGMS2023}.
A bound $\rho(a,a)=a^{1+o(1)}$ would even imply $\cR(k,k)\le(2+o(1))^k$.
Conversely, if $\cR(k,k)=O(2^k)$, then level colorings alone give at most $O(a)$ levels for the budgets $(a,a)$, as we show in Section~\ref{sec:finite}.
The product bound \eqref{eq:product} is an analog of the argument of Erdős and Szekeres.

Sections~\ref{sec:product} and \ref{sec:omega} prove Theorem~\ref{thm:product}.
Section~\ref{sec:finite} compares $\rho$ to a recursive upper bound $B$ and proves Theorem~\ref{thm:finite}.
Section~\ref{sec:leaves} proves Theorem~\ref{thm:leaves}.
In Section~\ref{sec:asymptotic} we determine the asymptotics of $B(a,b)$ for fixed $a$ and show why a binomial formula suggested by small values fails.

The accompanying Lean file verifies the finite case of \eqref{eq:product} and the elementary numerical argument in Section~\ref{sec:leaves} given the bounds on branch products and path length.
It does not cover the ordinal constructions, the combinatorial reductions to graph Ramsey numbers or the asymptotic analysis.

\section{The product bound}\label{sec:product}

The natural operations are commutative and associative, $\otimes$ is distributive over $\oplus$, the sum is strictly increasing in each argument, and so is the product if the other factor is positive.
By induction, $r(A)$ and $N_s(A)$ do not decrease when $A$ is enlarged.

\begin{lemma}\label{lem:union}
    If $U\cup V$ contains no infinite strictly increasing sequence, then
    $$
        r(U\cup V)\le r(U)\oplus r(V).
    $$
\end{lemma}

\begin{proof}
    We use induction on $r(U)\oplus r(V)$.
    Let $v\in U\cup V$, say $v\in U$.
    By definition $r(U_i(v))<r(U)$ for some $i$, and $r(V_i(v))\le r(V)$.
    The induction hypothesis gives
    $$
        r((U\cup V)_i(v))\le r(U_i(v))\oplus r(V_i(v))<r(U)\oplus r(V).
    $$
    Hence the term of $v$ in the definition of $r(U\cup V)$ is at most $r(U)\oplus r(V)$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:product}]
    Put $a=N_0(A)$ and $b=N_1(A)$.
    We use induction on $a\otimes b$, for all $A$ and $c$ simultaneously.
    If $A$ is empty, then both sides are zero.
    Let $v\in A$, so that $a,b>0$, and put $a_i=N_0(A_i^0(v))$ and $b_i=N_1(A_i^1(v))$.
    By \eqref{eq:ranks} we have $a_0\oplus a_1<a$ and $b_0\oplus b_1<b$.
    The set $A_i(v)$ is the union of $A_i^0(v)$, for which the two ranks are $a_i$ and at most $b$, and of $A_i^1(v)$, for which they are at most $a$ and $b_i$.
    By induction and Lemma~\ref{lem:union},
    \begin{equation}\label{eq:side}
        r(A_i(v))\le(a_i\otimes b)\oplus(a\otimes b_i)\qquad(i=0,1).
    \end{equation}
    The natural sum of the two right sides is
    $$
        \bigl((a_0\oplus a_1)\otimes b\bigr)\oplus\bigl(a\otimes(b_0\oplus b_1)\bigr)<(a\otimes b)\oplus(a\otimes b).
    $$
    So one of them is less than $a\otimes b$, and $\min_ir(A_i(v))+1\le a\otimes b$.
    This holds for all $v\in A$.
\end{proof}

\section{The first infinite values}\label{sec:omega}

Let $k=\lfloor\log_2(n+1)\rfloor$.
We first show that $N_0(A)\le n$ and $N_1(A)\le\omega$ imply $r(A)\le\omega k$, by induction on $n$.
For $n=0$ the set $A$ is empty.
Let $n\ge1$ and $v\in A$, with $a_i$ and $b_i$ as in Section~\ref{sec:product}.
Since $a_0+a_1\le n-1$, for some $i$ we have $a_i+1\le(n+1)/2$, hence $\lfloor\log_2(a_i+1)\rfloor\le k-1$.
The ordinal $b_i$ is finite, because $b_0\oplus b_1<\omega$.
By Lemma~\ref{lem:union}, the induction hypothesis for $A_i^0(v)$ and \eqref{eq:product} for $A_i^1(v)$,
$$
    r(A_i(v))\le\omega(k-1)\oplus nb_i<\omega k .
$$
As $\omega k$ is a limit ordinal, the term of $v$ in $r(A)$ is less than $\omega k$, and $r(A)\le\omega k$.

For the converse we construct sets $D_k\subset2^{<\omega}$ with colorings such that
$$
    r(D_k)=\omega k,\qquad N_0(D_k)=2^k-1,\qquad N_1(D_k)=\omega\qquad(k\ge1).
$$
Let $D_0=\varnothing$.
Given $D_{k-1}$, let $E_{k,m}$ consist of all binary sequences of length less than $m$, and of a copy of $D_{k-1}$ above each sequence of length $m$.
Two comparable nodes of the first kind have color $1$, a node of the first kind has color $0$ with all nodes of the copies above it, and the copies keep their colorings.
The set $D_k$ is the union of copies of $E_{k,m}$ above the pairwise incomparable nodes $1^m0$, $m\ge1$, where $1^m0$ is the sequence of $m$ ones followed by a zero.
By induction, $D_k$ contains no infinite increasing sequence.

Ranks of a union of pairwise incomparable parts are suprema of the ranks of the parts, since the same is true for the sets $A_i(v)$ and $A_i^s(v)$ in \eqref{eq:ranks}.
Every node of length $m-1$ in $E_{k,m}$ has rank at least $\omega(k-1)$ on both sides.
Going down through the $m$ levels we get $r(E_{k,m})\ge\omega(k-1)+m$, so $r(D_k)\ge\omega k$.
For a node $v$ of the first kind in $E_{k,m}$ the set $A_i^0(v)$ is a union of incomparable copies of $D_{k-1}$, and $A_i^1(v)$ consists of fewer than $2^m$ nodes.
Therefore
$$
    N_0(E_{k,m})=2N_0(D_{k-1})+1=2^k-1,\qquad N_1(E_{k,m})\le\omega,
$$
and $N_1(D_k)\ge\sup_m(2^m-1)=\omega$.
Together with the upper bound, $r(D_k)=\omega k$.
This proves the last statement of Theorem~\ref{thm:product}, since $n\ge2^k-1$ and $D_0$ covers the case $n=0$.

Finally, let $A$ be the union of copies of $D_k$ above the nodes $1^k0$, $k\ge1$.
Then $N_0(A)=N_1(A)=\omega$ and $r(A)=\sup_k\omega k=\omega^2=\omega\otimes\omega$.
This completes the proof of Theorem~\ref{thm:product}.

\section{Finite values}\label{sec:finite}

We prove Theorem~\ref{thm:finite}.
In a pattern $P$ every node $v$ has at most one minimal node of $P$ above it in each of the two directions, since two incomparable nodes of $P$ above $v$ in the same direction have their common initial segment in $P$.

\emph{Superadditivity.}
Let $r=\rho(a,b)$ and $r'=\rho(a',b')$, and take optimal colorings of the complete trees $B$ and $B'$ with $r$ and $r'$ levels.
If either tree is empty, the claim follows by monotonicity.
In the complete tree with $r+r'$ levels the first $r$ levels form $B$, and above every node of level $r$ there is a copy of $B'$ including this node.
We keep the colorings inside these blocks.
If $v\in B$ and $w$ belongs to one of the copies of $B'$, then we let $c(v,w)$ be the direction of $w$ from $v$, that is, $c(v,w)=i$ if $w$ extends $v$ followed by $i$.

Let $P$ be a homogeneous pattern in the resulting tree.
Suppose that two nodes $w,w'\in P$ lie in different copies of $B'$.
Then their longest common initial segment $v$ belongs to $P\cap B$, and $c(v,w)\ne c(v,w')$, a contradiction.
Hence $P$ consists of a homogeneous pattern in $B$ and a homogeneous pattern in one copy of $B'$.
Its size is at most $a+a'$ for color $0$ and at most $b+b'$ for color $1$.

\emph{Colorings of levels.}
Let $M=\cR(i+1,j+1)-1$, and take a graph on the vertices $1,\dots,M$ without $i+1$ pairwise adjacent and without $j+1$ pairwise nonadjacent vertices.
In the complete tree with $M$ levels let $c(v,w)=0$ if the levels of $v$ and $w$ are adjacent, and $c(v,w)=1$ otherwise.
In a homogeneous pattern $P$ of color $0$ all increasing sequences have at most $i$ nodes.
As every node of $P$ has at most two minimal nodes above it, $\abs P\le2^i-1$.
The same argument for color $1$ gives at most $2^j-1$ nodes, and \eqref{eq:ramsey} follows.

In fact the exact maximum number of levels for colorings depending only on the levels is
\begin{equation}\label{eq:level}
    \cR(i+1,j+1)-1,\qquad
    i=\lfloor\log_2(a+1)\rfloor,\quad j=\lfloor\log_2(b+1)\rfloor
\end{equation}
when $a,b\ge1$.
Indeed, any $i+1$ levels forming a clique of color $0$ support a complete binary pattern of size $2^{i+1}-1>a$.
Start at one node of the first chosen level and choose one descendant on each side at each successive chosen level.
The same reasoning applies to color $1$.
For example, the maximum in \eqref{eq:level} is only one at $(2,2)$, whereas $\rho(2,2)=2$.

\emph{A recursion for upper bounds.}
Let $B(a,b)=0$ if $a=0$ or $b=0$, and otherwise
\begin{equation}\label{eq:rec}
    B(a,b)=1+\max\ \min_{i=0,1}\bigl(B(a_i,b)+B(a,b_i)\bigr),
\end{equation}
with the maximum over all $a_0,a_1,b_0,b_1\ge0$ such that $a_0+a_1=a-1$ and $b_0+b_1=b-1$.
The function $B$ is symmetric and nondecreasing in each argument by induction on $a+b$.
For monotonicity, on increasing one budget by one, add the extra unit to either part of its split and use monotonicity for the smaller arguments.
As in \eqref{eq:side}, induction and Lemma~\ref{lem:union} give $r(A_i(v))\le B(a_i,b)+B(a,b_i)$ when $N_0(A)\le a$, $N_1(A)\le b$.
Any unused budget can be added to either part before applying \eqref{eq:rec}.
Thus $r(A)\le B(a,b)$.
Finally, replacing each smaller $B$ by the product of its arguments bounds the sum of the two sides by $2ab-a-b$.
Induction gives $\rho(a,b)\le B(a,b)\le ab$.

\emph{Small values.}
For $a=1$ we have $a_0=a_1=0$ and $B(1,b)=1+\max\min_iB(1,b_i)$, so that $B(1,b)=\lfloor\log_2(b+1)\rfloor$.
This value is attained by the complete tree with all pairs of color $1$.

We record a few upper bounds from \eqref{eq:rec}.
By symmetry we need only one order of the arguments.
For $a=2$ one $a_i$ is zero, so $B(2,b)\le 1+B(2,b-1)$.
This gives $B(2,2)\le2$ and $B(2,3)\le3$.
For $b=4$, if $a_i=0$ and $b_i\le2$, the corresponding sum in \eqref{eq:rec} is at most $2$.
If $b_i=3$, the other sum is $B(1,4)=2$.
Thus $B(2,4)\le3$.

For $B(3,3)$, if $a_i,b_i\le1$ for some $i$, the corresponding sum is at most $4$.
Otherwise the two splits are $(2,0)$ and $(0,2)$ up to interchanging the sides, and each sum is at most $3$.
This proves $B(3,3)\le5$.
For $B(3,4)$ the same bound holds.
Indeed, one $b_i$ is at most $1$.
If $a_i\le1$ the sum on this side is at most $4$.
If $a_i=2$ the other sum is $B(3,3-b_i)$, which is at most $3$ when $b_i=1$, and the first sum is at most $3$ when $b_i=0$.
Finally $B(4,4)\le6$.
If any entry of the split is zero, its side contributes at most $B(3,4)\le5$.
Otherwise one side has $a_i=1$ and $b_i\le2$, giving at most $B(1,4)+B(4,2)\le5$.
The matching lower bounds follow from $\rho(3,3)\ge\cR(3,3)-1=5$ and $\rho(4,4)\ge\rho(3,3)+\rho(1,1)$.

For the remaining values we give a direct argument.
Throughout it we call colors $0,1$ red and blue and assume that red patterns have size at most two.
At every node at least one direction is entirely blue from that node.
Otherwise a red descendant on each side would give a red pattern of size three.
Also any two comparable red descendants of the node form a blue pair.

\begin{lemma}\label{lem:partition}
    In a complete tree of $m\ge1$ levels under this assumption, suppose the nodes can be partitioned into $U,V$ with every comparable pair in $U$ blue and every comparable pair in $V$ red.
    Then there is a blue pattern of at least $2^{m-1}$ nodes.
\end{lemma}

\begin{proof}
    For $m=1$ this is immediate.
    If the root belongs to $V$, any side entirely blue from it lies in $U$.
    Take the root and a whole subtree on a side entirely blue from it.
    If the root belongs to $U$, take a blue pattern of size at least $2^{m-2}$ on such a side by induction.
    On the other side the nodes in $U$ have rank at least $m-2$ by Lemma~\ref{lem:union}, since $r(V)\le1$.
    Indeed, a complete binary pattern of two levels in $V$ would be a red pattern of size three.
    The nodes of $U$ on this side thus contain a complete binary pattern of $2^{m-2}-1$ nodes, all blue to each other on comparable pairs and to the root.
    Joining the two patterns at the root proves the assertion.
\end{proof}

On the complete tree of $m\ge1$ levels let $h_m$ be the minimum of $N_1$ subject to $N_0\le2$.
Then $h_1=1$ and $h_m\ge1+h_{m-1}$ for $m\ge2$ by the entirely blue direction at the root.
For $m\ge3$ let $V$ consist of the nodes on the other side that are blue from the root, and $U$ of the rest.
All comparable pairs in $U$ are blue.
If $V$ is empty, the whole side gives a blue pattern of size $2^{m-1}-1$.
If $N_1(V)=1$, every comparable pair in $V$ is red, so Lemma~\ref{lem:partition} gives a blue pattern of size at least $2^{m-2}$ on this side.
In all cases we can join a blue pattern in $V$ to one on the entirely blue side using the root.
Consequently
\begin{equation}\label{eq:hmin}
    h_m\ge\min\{2^{m-1}-1,\ \max(2^{m-2},h_{m-1}+2),\ h_{m-1}+3\}.
\end{equation}
This gives $h_2\ge2$, $h_3\ge3$, $h_4\ge5$, $h_5\ge8$ and $h_6\ge11$, using $h_2\ge1+h_1$ to start.

For equality through $m=5$ take a two-level tree with the two pairs of different colors.
On three levels let the root see one side entirely in blue and the other entirely in red.
Use the two-level coloring on the first side and only blue pairs on the second, giving $h_3=3$.

For $m=4,5$ use an optimal coloring on one side, entirely blue from the root.
On the other side color the bottom level blue from the root and all other nodes red from the root.
Within that side a pair $(v,w)$ is red exactly when $w$ is on the bottom level and is in direction $0$ from $v$.
This rule gives no red pattern of size three, since the red descendants of any node lie on one side and have only blue comparable pairs among them.
Within this subtree of $m-1$ levels the largest blue pattern has size $2^{m-2}$.
Indeed, for the same rule on $l$ levels its size $u_l$ satisfies $u_1=1$ and
$$
    u_l=1+u_{l-1}+(2^{l-2}-1)=2^{l-1}\qquad(l\ge2),
$$
since at the root we may take an optimal pattern in direction $1$ and precisely the nodes above the bottom level in direction $0$.
A pattern avoiding this root lies on one side and has size at most $u_{l-1}$.
A blue pattern using the original root can use at most one bottom node from the second side.
Hence $h_m\le\max(2^{m-2},h_{m-1}+2)$, proving $h_4=5$ and $h_5=8$.
Since $\rho(2,b)\ge m$ exactly when $b\ge h_m$, this completes the proof of Theorem~\ref{thm:finite}.

The recursive bound can be strict even for small arguments.
For example, $\rho(2,7)=4$ whereas $B(2,7)=5$ by \eqref{eq:rec}.
Also $17\le\rho(7,7)\le19$ by \eqref{eq:ramsey}, $\cR(4,4)=18$ \cite[Table~Ia]{Radziszowski} and $B(7,7)=19$.
We return to $B$ in Section~\ref{sec:asymptotic}.

\section{Arbitrary trees}\label{sec:leaves}

Let $T$ be a finite rooted tree in which every inner node has two children.
We regard its nodes as finite binary sequences.
For a set $A$ of inner nodes let $L(A)$ be the largest number of leaves in a family such that the meets of any two different leaves of the family belong to $A$.
The set of pairwise meets of a family of $l\ge1$ leaves is a pattern with $l-1$ nodes, by induction at the first split.
Conversely, a nonempty pattern has a least node $v$.
Realize the two subpatterns in the directions from $v$ recursively, using one arbitrary leaf on a side with empty subpattern.
The combined family has precisely the given pattern of meets.
So $L(A)-1$ is the largest size of a pattern in $A$, and $L(\varnothing)=1$.

\begin{lemma}\label{lem:leaves}
    $L(U\cup V)\le L(U)L(V)$ for any sets $U$ and $V$ of inner nodes.
\end{lemma}

\begin{proof}
    We use induction on the size of the tree, the one-leaf case being immediate.
    For a node set $A$ let $A_0$ and $A_1$ be its parts in the two subtrees at the root.
    If the root is not in $U\cup V$, then $L(U\cup V)=\max_iL(U_i\cup V_i)$, and the claim follows from the induction hypothesis.
    Suppose that the root belongs to $U$.
    Then
    $$
        L(U\cup V)=\sum_iL(U_i\cup V_i)\le\sum_iL(U_i)L(V_i)\le L(V)\sum_iL(U_i)=L(U)L(V).
    $$
    The case when the root belongs to $V$ is symmetric.
\end{proof}

\begin{lemma}\label{lem:ramsey}
    Write $R_{a,b}=\cR(a+1,b+1)$ for $a,b\ge1$ and let $s=a+b$.
    Then $3(R_{a,b}-1)+1\le 2^s$.
    Moreover, for some absolute $\eta>0$,
    $$
        R_{a,b}\le 2^{(1-\eta)s}
    $$
    whenever $s$ is sufficiently large, uniformly in $a,b$.
\end{lemma}

\begin{proof}
    By the Erdős--Szekeres bound \cite{ErSz1935} we have $R_{a,b}\le\binom{s}{a}$.
    For $2\le s\le4$ the largest binomial coefficients are $2,3,6$, respectively.
    For $s=5$ every coefficient is at most $10<2^5/3$, and Pascal's identity propagates the bound $2^s/3$.

    For the second assertion take $1<D<4$ with $\cR(k,k)\le D^k$ for all sufficiently large $k$ by \cite{CGMS2023}.
    Fix $0<\tau<1/2$ so that $(1/2+\tau)\log_2 D<1$.
    If $\max(a,b)\le(1/2+\tau)s$, then $R_{a,b}\le D^{(1/2+\tau)s+1}$ for large $s$.
    Otherwise $p=a/s$ satisfies $\abs{p-1/2}>\tau$, and the binomial theorem gives
    $$
        \binom{s}{a}\le p^{-a}(1-p)^{-b}=2^{sH(p)},
        \qquad H(p)=-p\log_2p-(1-p)\log_2(1-p).
    $$
    Since $H$ attains its unique maximum $1$ at $1/2$, the two bounds give the required uniform gap.
\end{proof}

We estimate the product of the sizes of the two branches at each split.
On following the larger branch this product controls the decrease in the square of the number of leaves.

\begin{proposition}\label{prop:leaves}
    If $N_0(A)\le a$, $N_1(A)\le b$, then
    $$
        \log_2 L(A)\le (1-\delta)ab+\delta
    $$
    for some absolute $0<\delta<1$.
    The estimate with $\delta=0$ uses only the first part of Lemma~\ref{lem:ramsey}.
\end{proposition}

\begin{proof}
    Put $C=1-\delta$, initially allowing $0\le\delta<1/2$.
    We use induction on $a+b$.
    If $a=0$ or $b=0$, then $L(A)=1$.
    If $a=b=1$, no two nodes of $A$ are comparable, so $L(A)\le2$.
    Suppose $a,b\ge1$ and $s=a+b\ge3$.
    For each $v\in A$ define $a_i,b_i$ as in Section~\ref{sec:product}.
    Lemma~\ref{lem:leaves} and the induction hypothesis give
    $$
        \log_2 L(A_i(v))\le C(a_i b+a b_i)+2\delta.
    $$
    Summing over the two directions and using $a_0+a_1\le a-1$ and $b_0+b_1\le b-1$ gives
    \begin{equation}\label{eq:branch}
        L(A_0(v))L(A_1(v))\le 2^{C(2ab-s)+4\delta}=:P.
    \end{equation}

    Take a family of $L(A)$ leaves with all meets in $A$.
    While at least two leaves remain, split the current family at its meet $v$ and retain a larger part.
    If the sizes are $x\ge y$, then $xy\le P$ by \eqref{eq:branch}, and
    $$
        (x+y)^2-x^2=2xy+y^2\le3xy\le3P.
    $$
    The successive meets form a chain in $A$.
    Every monochromatic clique on this chain is a homogeneous pattern, so there are at most $R_{a,b}-1$ splits.
    Telescoping down to the last leaf yields
    $$
        L(A)^2\le1+3(R_{a,b}-1)P .
    $$

    After division by $2^{2Cab+2\delta}$ it suffices to show
    \begin{equation}\label{eq:gap}
        2^{-2Cab-2\delta}+3(R_{a,b}-1)2^{-Cs+2\delta}\le1 .
    \end{equation}
    At $\delta=0$ this holds strictly, since $2ab>s$ for $s\ge3$ and $3(R_{a,b}-1)+1\le2^s$.
    This proves the elementary bound.
    Now take $\eta$ as in Lemma~\ref{lem:ramsey}.
    For $0\le\delta\le\eta/2$ and $\eta<1$, the left side tends to zero uniformly as $s$ tends to infinity, since $ab\ge s-1$ and the second term is at most $3\cdot 2^{-\eta s/2+\eta}$ for large $s$.
    For the finitely many remaining pairs, strictness at zero and continuity give a common $\delta>0$.
    This choice works throughout the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:leaves}]
    Let $A$ be the set of all inner nodes.
    For every comparable pair $v,w\in A$ with $w$ properly extending $v$, take two leaves meeting at $w$ and one on the opposite side of $v$.
    The color $c(v,w)$ of this triple is well defined by hypothesis.
    Consider a set of leaves and the pattern $P$ of its meets.
    If $v,w\in P$ and $w$ properly extends $v$, then there are two leaves of the set with meet $w$ and a third one on the other side of $v$, and this triple has color $c(v,w)$.
    All triples arise in this way.
    So the triples of the set have one color $s$ if and only if $P$ is homogeneous of color $s$.
    The largest such set has $N_s(A)+1$ leaves.

    Thus $a=N_0(A)$, $b=N_1(A)$ and $N=L(A)$, so Proposition~\ref{prop:leaves} proves \eqref{eq:leafmain}.
\end{proof}

For the complete tree the number of leaves is $2^m$ when there are $m$ levels of inner nodes.
Hence $\rho(a,b)\le(1-\delta)ab+\delta$ for $a,b\ge1$.
Conversely, for each $\gamma<101/31$ and all sufficiently large $t$, \eqref{eq:linear} gives a complete tree of at least $2^{\gamma t}$ leaves with no homogeneous set of $t$ leaves.
The growth question for the exponent is still open.

\section{Growth of the recursive upper bound}\label{sec:asymptotic}

At dyadic arguments the bound \eqref{eq:rec} initially appears to reproduce the binomial bound for Ramsey numbers.
Indeed, taking equal splits on both sides gives, by Pascal's identity,
\begin{equation}\label{eq:binom}
    B(2^i-1,2^j-1)\ge\binom{i+j}{i}-1.
\end{equation}
Equality holds for $1\le i,j\le5$ by direct calculation.
But for each fixed $i\ge2$ the two sides have different orders as $j$ grows.

\begin{theorem}\label{thm:asym}
    For every fixed integer $a\ge1$, as $j\to\infty$,
    \begin{equation}\label{eq:asym}
        B(a,2^j-1)\sim\frac{j^a}{a!\,(a-1)!\,(\log_2 j)^{a-1}} .
    \end{equation}
    In particular, for fixed $i\ge2$ the ratio of the two sides of \eqref{eq:binom} tends to infinity.
\end{theorem}

This is an asymptotic formula for an upper bound on $\rho$.
The distinction matters already at $(2,7)$.
By monotonicity one may replace $2^j-1$ on the left of \eqref{eq:asym} by $b$ and $j$ on the right by $\log_2(b+1)$.

Write $F_a(y)=B(a,y-1)$ for integers $y\ge1$ and $f_a(k)=F_a(2^k)$.
Then $F_a(1)=F_0(y)=0$ and for $a\ge1$, $y\ge2$,
\begin{equation}\label{eq:shift}
    F_a(y)=1+\max\min_{i=0,1}\bigl(F_{p_i}(y)+F_a(y_i)\bigr),
\end{equation}
where $p_0+p_1=a-1$, $p_i\ge0$, $y_0+y_1=y$ and $y_i\ge1$.
All splits are integral.

\begin{lemma}\label{lem:block}
    For $a\ge2$, $k\ge0$, $d\ge1$ and $j=k+d$,
    \begin{align}
        f_a(j)-f_a(k)&\ge\min\{2^d-1,1+f_{a-1}(k)\},\label{eq:blo}\\
        f_a(j)-f_a(k)&\le 1+f_{a-1}(j)+2^d+d(1+f_{a-2}(j)).\label{eq:bhi}
    \end{align}
\end{lemma}

\begin{proof}
    Put $x=2^k$.
    For $2\le t\le2^d$, take the splits $(a-1,0)$ and $(x,(t-1)x)$ in \eqref{eq:shift}.
    Then
    $$
        F_a(tx)\ge1+\min\{f_{a-1}(k)+f_a(k),F_a((t-1)x)\}.
    $$
    Iterating gives \eqref{eq:blo}.

    For the reverse estimate start at $y=2^j$ and use a maximizing split at each step while $y>x$.
    Either side of the minimum gives an upper bound.
    If both $p_i\le a-2$, choose a side with $y_i\le y/2$.
    Passing to $y_i$ costs at most $1+f_{a-2}(j)$, and there are at most $d$ such halvings.
    Otherwise relabel so that $p_0=a-1$ and $p_1=0$.
    If $y_0\le x$, stop with the upper bound $1+f_{a-1}(j)+f_a(k)$.
    If $y_0>x$, pass to $y_1$ at cost one.
    This decreases $y$ by more than $x$, so it happens at most $2^d$ times.
    If the process reaches $y\le x$, the remaining value is at most $f_a(k)$.
    Adding the costs proves \eqref{eq:bhi}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:asym}]
    Denote the right side of \eqref{eq:asym} by $g_a(j)$.
    We have $f_1(j)=j$ and $f_0(j)=0$.
    Fix $a\ge2$ and assume the result for all smaller positive indices.
    For large $j$ put
    $$
        d_\pm=\left\lfloor(a-1)\log_2 j\ \pm\sqrt{\log_2 j}\right\rfloor .
    $$
    Both choices satisfy $d_\pm\sim(a-1)\log_2 j$.
    Since $g_a'(t)\sim a g_a(t)/t$, the mean value theorem gives
    \begin{equation}\label{eq:derivative}
        g_a(j)-g_a(j-d_\pm)\sim g_{a-1}(j).
    \end{equation}
    Indeed, $g_a(j)/g_{a-1}(j)=j/(a(a-1)\log_2 j)$.

    In \eqref{eq:blo} take $d=d_+$ and $k=j-d_+$.
    Then $2^{d_+}/g_{a-1}(j)\to\infty$ and $f_{a-1}(k)\sim g_{a-1}(j)$.
    In \eqref{eq:bhi} take $d=d_-$ and $k=j-d_-$.
    Now $2^{d_-}=o(g_{a-1}(j))$ and $d_-(1+f_{a-2}(j))=o(g_{a-1}(j))$.
    Thus for any $\varepsilon>0$ and all sufficiently large $j$,
    \begin{align*}
        f_a(j)-f_a(j-d_+)&\ge(1-\varepsilon)(g_a(j)-g_a(j-d_+)),\\
        f_a(j)-f_a(j-d_-)&\le(1+\varepsilon)(g_a(j)-g_a(j-d_-)).
    \end{align*}
    Iterate each inequality separately, recalculating the step at each new index until it falls below the fixed threshold.
    Both sides telescope, leaving a bounded error at the final index.
    Division by $g_a(j)$ and then letting $\varepsilon$ tend to zero prove \eqref{eq:asym}.
    For $a=2^i-1$ and $i\ge2$ we have $a>i$, whereas the right side of \eqref{eq:binom} has degree $i$ in $j$.
\end{proof}

\begin{remark}\label{rem:inverse}
    For $i=2$ the first strict inequality in \eqref{eq:binom} occurs at $j=33$.
    Here is a short way to reproduce the calculation with integers.
    For $a=1,2,3$ set $m_a(r)=\min\{y\ge1:F_a(y)\ge r\}$.
    We have $m_a(0)=1$ and $m_1(r)=2^r$.
    For $r\ge1$ put
    $$
        T_a(r)=\min_{0\le u<r}\max\{m_{a-1}(u),m_a(r-1)+m_a(r-1-u)\}
        \qquad(a=2,3).
    $$
    Then
    \begin{align*}
        m_2(r)&=T_2(r),\\
        m_3(r)&=\min\left\{T_3(r),\ \min_{0\le u<r}\max\{2^u,2m_3(r-1-u)\}\right\}.
    \end{align*}
    Indeed, for the split $(a-1,0)$ in \eqref{eq:shift}, requiring a contribution of at least $u$ from $F_{a-1}(y)$ costs $y\ge m_{a-1}(u)$.
    We ask the two parts of $y$ to supply at least $r-1-u$ and $r-1$, respectively, giving the second entry in the maximum.
    These requirements suffice, and taking $u=\min\{r-1,F_{a-1}(y)\}$ shows that the minimum accounts for every feasible split.
    For $(1,1)$ the contribution $F_1(y)$ is common to both sides, which gives the other term for $m_3$.
    Iterating up to $r=596$ gives $m_3(c_j)\le2^j<m_3(c_j+1)$ for $1\le j\le32$, where $c_j=\binom{j+2}{2}-1$, and
    $$
        m_3(595)=8\,509\,105\,241\le 2^{33}<8\,668\,488\,793=m_3(596).
    $$
    Thus $B(3,2^{33}-1)=595$, while $\binom{35}{2}-1=594$.
    The asymptotic argument is independent of this calculation.
\end{remark}


\begin{thebibliography}{99}
    \raggedright

    \bibitem{CGMS2023}
    M.~Campos, S.~Griffiths, R.~Morris and J.~Sahasrabudhe,
    \emph{An exponential improvement for diagonal Ramsey},
    Ann. of Math. (2) \textbf{203} (2026), 869--932,
    \href{https://doi.org/10.4007/annals.2026.203.3.4}{doi:10.4007/annals.2026.203.3.4}.

    \bibitem{Carruth1942}
    P.~W. Carruth,
    \emph{Arithmetic of ordinals with applications to the theory of ordered Abelian groups},
    Bull. Amer. Math. Soc. \textbf{48} (1942), 262--271.

    \bibitem{CFS2010}
    D.~Conlon, J.~Fox and B.~Sudakov,
    \emph{Hypergraph Ramsey numbers},
    J. Amer. Math. Soc. \textbf{23} (2010), 247--266.

    \bibitem{CFS2013}
    D.~Conlon, J.~Fox and B.~Sudakov,
    \emph{An improved bound for the stepping-up lemma},
    Discrete Appl. Math. \textbf{161} (2013), 1191--1196.

    \bibitem{EHR1965}
    P.~Erdős, A.~Hajnal and R.~Rado,
    \emph{Partition relations for cardinal numbers},
    Acta Math. Acad. Sci. Hungar. \textbf{16} (1965), 93--196.

    \bibitem{ErSz1935}
    P.~Erdős and G.~Szekeres,
    \emph{A combinatorial problem in geometry},
    Compositio Math. \textbf{2} (1935), 463--470.

    \bibitem{JKSY2022}
    B.~Jartoux, C.~Keller, S.~Smorodinsky and Y.~Yuditsky,
    \emph{On multicolor Ramsey numbers and subset coloring of hypergraphs},
    SIAM J. Discrete Math. \textbf{36} (2022), 1848--1860.

    \bibitem{Lysenstoen2026}
    C.~Lysenstøen,
    \emph{Improving the stepping-up lemma for hypergraph Ramsey numbers, with proofs verified in Lean},
    preprint, \href{https://arxiv.org/abs/2612.00040v1}{arXiv:2612.00040v1} (2026).

    \bibitem{Radziszowski}
    S.~P. Radziszowski,
    \emph{Small Ramsey numbers},
    Electron. J. Combin., Dynamic Survey DS1, revision~18 (2026),
    \href{https://doi.org/10.37236/21}{doi:10.37236/21}.
\end{thebibliography}
\end{document}